\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=150mm,textheight=238mm,centering,headsep=7mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage{xcolor}
\definecolor{navy}{RGB}{19,64,102}
\makeatletter
\def\section{\@startsection{section}{1}%
  \z@{1.0\linespacing\@plus.35\linespacing}{.65\linespacing}%
  {\normalfont\large\scshape\centering}}
\makeatother
\usepackage[unicode,colorlinks=true,allcolors=navy,bookmarksnumbered=true,
  bookmarksdepth=3,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Exact G2-structures on closed seven-manifolds},
  pdfauthor={Jinxi Zhang},pdfsubject={Differential geometry},
  pdfkeywords={Exact G2-structures, closed G2-structures, exact three-forms,
    Anosov flows, Lorentz frame bundles, Cannon--Thurston maps}}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmr.tex}{}{}
\fi

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\Cinf}{\mathcal C}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Lie}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\divg}{\operatorname{div}_g}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\id}{\mathrm{id}}

\title[Exact \(G_2\)-structures on closed seven-manifolds]
  {Exact \(G_2\)-structures on closed seven-manifolds}
\author{Jinxi Zhang}
\email{\href{mailto:jz760@cam.ac.uk}{jz760@cam.ac.uk}}
\date{}

\begin{document}

\begin{abstract}
We construct exact $G_2$-structures on closed seven-manifolds, answering a question of
Fino and Raffero. One example is aspherical and parallelizable, with the integral
cohomology ring of $S^1\times S^3\times S^3$. The construction starts on a circle bundle
over a fibred hyperbolic three-manifold. In suitable circle coordinates a continuous
field of lifted geodesic directions has zero mean on each fibre. We smooth this
field by fibrewise convolution and reverse its sign. The resulting field $D$ satisfies
$\iota_D\Omega=d\gamma$ for a volume form $\Omega$ and a two-form $\gamma$.
The normal bundle of $D$ carries a Lorentz metric $q$ with $\Lie_Dq$ positive
definite. These two properties give an exact positive three-form on a compact
quotient of the Lorentz frame bundle.
\end{abstract}
\maketitle

\section{Introduction}

A $G_2$-structure on a seven-manifold $M$ is given by a positive three-form $\varphi$,
that is, a three-form whose pointwise stabilizer is the compact group $G_2$. If $M$ is
closed and $\varphi$ is torsion-free, then $\varphi$ is harmonic for the induced metric
$g_\varphi$, so $[\varphi]\ne0$.

Fino and Raffero \cite[Problem~4.1]{FR} asked whether some closed manifold admits
an \emph{exact} $G_2$-structure $\varphi=d\beta$. We answer this question affirmatively.

\pdfbookmark[2]{Theorem A. Existence and topology}{result-A}
\begin{mainthm}\label{main}
There exists a closed, connected, aspherical seven-manifold $M$ with a smooth two-form $\beta$
such that $d\beta$ is positive everywhere. One can take $M$ parallelizable with
\[
  H^*(M;\Z)\cong H^*(S^1\times S^3\times S^3;\Z)
\]
as graded rings. There are also examples with arbitrarily large first Betti number.
\end{mainthm}

The example with this cohomology ring has $b_3=2$. It remains open whether a
closed manifold with $b_3=0$, in particular $S^7$, can admit a closed
$G_2$-structure \cite[\S1]{FFR}.

An exact positive form also gives a common direction in which one can increase
the volume in every cohomology class.

\pdfbookmark[2]{Corollary 1.1. Volume in each cohomology class}{volume-rays}
\begin{corollary}\label{rays}
On each manifold in Theorem~\ref{main}, let $d\beta$ be an exact positive form.
For every closed three-form $\xi$, the forms $\xi+t\,d\beta$ are positive for all
sufficiently large $t$, and their volumes tend to infinity as $t\to\infty$.
\end{corollary}

\begin{proof}
As $d\beta+t^{-1}\xi$ converges uniformly to $d\beta$,
openness of the positive orbit and compactness of $M$ imply that $\xi+t\,d\beta$ is positive
for all sufficiently large $t$. The volume density is homogeneous of degree $7/3$, so
\[
 t^{-7/3}\Vol(M,g_{\xi+t\,d\beta})\longrightarrow \Vol(M,g_{d\beta})>0 .\qedhere
\]
\end{proof}

\subsection{Related work}
Mayther \cite[Theorems~1.1 and~1.3]{Ma} proved that Hitchin's volume functional \cite{Hi}
is unbounded above in certain cohomology classes on two closed seven-manifolds.
On each $M$ in Theorem~\ref{main}, Corollary~\ref{rays} gives a single direction
$d\beta$ along which the volume tends to infinity in every class.

Suppose $\varphi=d\beta$ on a closed manifold. Neither of the irreducible
$G_2$-components $\beta_7$ and $\beta_{14}$ can vanish identically. Applying Stokes'
theorem to $\beta^3$, Kennon \cite[Theorem~3.2]{Ke} obtained the identity
\[
                 2\|\beta_7\|_{L^2}^2=\|\beta_{14}\|_{L^2}^2 .
\]

Freibert and Salamon \cite[Corollary~5.6]{FS} ruled out invariant exact structures on compact
quotients of almost nilpotent Lie groups. Fino, Mart\'in-Merch\'an and Raffero
\cite[Theorem~1.1]{FMR} extended this obstruction to invariant forms on all compact
lattice quotients of simply connected Lie groups. In our examples a Lie group
quotient occurs as the fibre of a bundle over a four-manifold.

Fino and Raffero \cite[Problem~3.5]{FR} also asked whether compact expanding Laplacian
solitons exist. For $d\varphi=0$ and $\Delta_\varphi=dd_\varphi^*+d_\varphi^*d$, Cartan's
formula gives
\[
 \Delta_\varphi\varphi=\lambda\varphi+\Lie_Y\varphi
 \quad\Longrightarrow\quad
 \lambda\varphi=d\big(d_\varphi^*\varphi-\iota_Y\varphi\big).
\]
A compact soliton with nonzero torsion has $\lambda>0$ \cite[Proposition~9.5]{LW}.
In the notation of Lin's preprint \cite[(3) and Corollary~1]{Li}, $(\lambda,Y)=(-\rho,-X)$.
Thus an expanding soliton requires a primitive of the specific form
$\lambda^{-1}(d_\varphi^*\varphi-\iota_Y\varphi)$, with $\lambda>0$ constant.
Theorem~\ref{main} leaves this additional condition open.

\subsection{The construction}
We reduce Theorem~\ref{main} to a problem about flows on a
four-manifold~$B$. Our examples fit into a sequence of bundles
\[
 M^7 \xrightarrow{\ G/\Lambda\ } B^4
       \xrightarrow{\ S^1\ } N^3 \xrightarrow{\ \Sigma\ } S^1,
 \qquad G=\SO_0(2,1),
\]
where the labels denote fibres. Here $N$ is hyperbolic, $\Sigma$ is a closed surface of genus
at least two, and $\Lambda$ is a cocompact lattice in $G$.

For a nowhere vanishing vector field $D$ on $B$, write $Q=TB/\R D$ for its normal bundle.
The differential of the flow acts on $Q$. We identify covariant tensors on $Q$ with
tensors on $TB$ that vanish on insertion of $D$. This identification commutes with $\Lie_D$.

\pdfbookmark[3]{Theorem B. A flow on a circle bundle}{result-B}
\begin{mainthm}\label{base}
Let $N$ be a closed oriented hyperbolic three-manifold fibred over the circle with closed
connected fibre $\Sigma$ of genus at least two. Let $B\to N$ be the circle bundle associated to
the action of $\pi_1(N)$ on the ideal boundary of $\widetilde\Sigma$. There is a smooth
structure on this bundle for which $B$ admits a smooth volume form $\Omega$, a smooth nowhere
vanishing field $D$ and a smooth time-oriented Lorentz metric $q$ of signature $(+,+,-)$ on $Q$
such that
\begin{equation}\label{conditions}
       \iota_D\Omega=d\gamma,\qquad
       \Lie_D q>0\quad\text{on }Q
\end{equation}
for some smooth two-form $\gamma$ on $B$.
\end{mainthm}

The metric $q$ must be indefinite. Since $\eta=\iota_D\Omega$ is closed,
$\Lie_D\Omega=0$ and $\Lie_D\eta=0$. If $q$ were positive definite, orienting
$Q$ by $\eta$ would give
\[
       D\log\frac{\vol_q}{\eta}
          =\tfrac12\operatorname{tr}_q(\Lie_Dq)>0,
\]
which is impossible at a maximum of $\vol_q/\eta$. Replacing $(D,q)$ by
$(-D,-q)$ also rules out negative definite $q$. For a Lorentz metric, contraction
in the timelike direction contributes positively to $\Lie_Dq$.

\subsection{From the flow to the three-form}
In Section~\ref{frame} we pair a connection form on the Lorentz frame bundle of $Q$
with its tautological form. The resulting two-form $\beta_0$ descends to a compact
quotient $\pi\colon M\to B$. The inequality in \eqref{conditions} makes a triple of two-forms
in $d\beta_0$ definite. Since $\eta$ is exact, we can then adjust one coefficient to obtain
a positive form
\[
                       \varphi_L=d(\beta_0-L\pi^*\gamma)
                       \qquad (L\gg1).
\]

\subsection{Constructing the flow}
Our starting point for Theorem~\ref{base} is the construction of codimension-one Anosov
flows by Fenley, Mann and Potrie \cite[Theorem~1.2]{FMP}. A boundary map assigns
a geodesic direction to each point of a circle bundle. At the end of \cite[\S4]{FMP}, the authors discuss
volume-preserving realizations via Asaoka's theorem \cite{As}. Volume preservation
gives $d\eta=0$. Exactness requires all periods of $\eta$ to vanish. For instance, if
the flow has a closed transverse section, the integral of $\eta$ over that section,
oriented by the flow, is positive.

In Sections~\ref{visual} and~\ref{smoothing} we choose circle coordinates in which the
field has mean zero on every fibre. The smoothed field still has mean zero and preserves
volume. We use both facts to construct an explicit primitive for the volume contraction.

The derivative in the circle direction may grow as the smoothing scale tends to zero.
Section~\ref{est} shows how a quadratic cancellation offsets this growth.
In Section~\ref{topology} we choose the surface bundle and the lattice to obtain the
topology in Theorem~\ref{main}.

\section{The Lorentz frame bundle}\label{frame}

Let $B$ be any closed, connected, oriented four-manifold with data as in \eqref{conditions}.
Set $\eta=\iota_D\Omega$ and orient $Q$ by $\eta$. Let $\mathcal P\to B$ be the bundle of
oriented and time-oriented orthonormal frames of $(Q,q)$. Its structure group
$G=\SO_0(2,1)\cong\PSL(2,\R)$ admits cocompact lattices, for instance surface groups.
The right action of any such lattice $\Lambda$ on $\mathcal P$ is free and proper,
as one sees in a local trivialization. Thus
\[
              \pi\colon M=\mathcal P/\Lambda\longrightarrow B
\]
is a smooth bundle with closed connected fibre $G/\Lambda$. We also write $\pi$ for
the projection of $\mathcal P$ onto $B$.

\subsection{A two-form on the quotient}
Let $s=\operatorname{diag}(1,1,-1)$, with diagonal entries $s_i$. The Lorentz cross product,
defined by
\[
                   s(u\times_s v,w)=\det(u,v,w),
\]
identifies $\R^3$ with the Lie algebra of $G$ by $u\mapsto(u\times_s\cdot)$. This
identification intertwines the standard and adjoint actions. The standard basis satisfies
$[E_j,E_k]=s_i E_i$ for cyclic $(i,j,k)$.

Take a principal connection $\vartheta$ on $\mathcal P$, viewed as an $\R^3$-valued one-form.
The tautological form $e$ is given at a frame $p\colon\R^3\to Q_{\pi(p)}$ by
\[
                    e_p(V)=p^{-1}\big([d\pi_p(V)]\big).
\]
Under right translation by a constant $g\in G$, both forms transform by $g^{-1}$.
Since $g$ preserves $s$, the two-form
\[
           \beta_0=s(\vartheta\wedge e)=\sum_i s_i\vartheta^i\wedge e^i
\]
is invariant under the right action of $G$. Since $\Lambda$ is discrete, invariance
under $\Lambda$ suffices for $\beta_0$ to descend to $M$. Right translation by $g$
induces a diffeomorphism of $M$ only if $g$ normalizes $\Lambda$.

\begin{proposition}\label{lift}
\pdfbookmark[3]{Proposition 2.1. The positivity threshold}{positivity-threshold}%
For each connection there is a smooth function $L_*\colon B\to\R$ such that, for $L\in\R$,
\[
                  \varphi_L=d(\beta_0-L\pi^*\gamma)
\]
is positive at a point over $x$ if and only if $L>L_*(x)$. In particular, $\varphi_L$ is an
exact $G_2$-structure for $L>\max_B L_*$.
\end{proposition}

\subsection{The transverse derivative}
Fix a local section of $\mathcal P$, and denote the pullbacks of $e$ and $\vartheta$ by $e$ and
$A$, respectively. In the group coordinate $g$, write $\theta=dg\,g^{-1}$ for the right
Maurer--Cartan form. It descends to $G/\Lambda$ and satisfies
$d\theta^i=s_i\theta^j\wedge\theta^k$ for cyclic $(i,j,k)$. In this trivialization
the two forms on the frame bundle are $g^{-1}e$ and $g^{-1}(\theta+A)$,
using the cross product identification. Hence $\beta_0=s((\theta+A)\wedge e)$ and
\begin{equation}\label{seven}
 \varphi_L=\sum_{\cyc} e^i\wedge\theta^j\wedge\theta^k
       -\sum_l s_l\theta^l\wedge de^l
       +d\big(s(A\wedge e)\big)-L\eta ,
\end{equation}
where we suppress pullbacks from $B$.

Choose a one-form $\sigma$ on $B$ with $\sigma(D)=1$. Let $X_i$ be dual to $e^i$ in $\ker\sigma$.
Write $e^{123}=e^1\wedge e^2\wedge e^3$ and $\eta=m e^{123}$ with $m>0$. The matrix
\[
 K_{li}=s_l\,de^l(D,X_i)=s_l\,(\Lie_D e^l)(X_i)
\]
has positive definite symmetric part. Indeed, differentiating $q=\sum_l s_l\,e^l\otimes e^l$
gives
\begin{equation}\label{sym}
              S_{ij}:=\tfrac12(K_{ij}+K_{ji})
                  =\tfrac12(\Lie_D q)(X_i,X_j).
\end{equation}
In the coframe $(e,\sigma,\theta)$, every term in \eqref{seven} contains an $e$ factor.
The last two terms come from $B$, so each contains at least two. The terms
with exactly one $e$ factor sum to $\sum_i e^i\wedge\omega_i$, where
\begin{equation}\label{triple}
 \omega_i=\theta^j\wedge\theta^k+\sum_l K_{li}\,\sigma\wedge\theta^l
              \qquad ((i,j,k)\ \text{cyclic}).
\end{equation}
The plus sign comes from $-\theta^l\wedge\sigma\wedge e^i=e^i\wedge\sigma\wedge\theta^l$. On
the four-plane $V=\bigcap_i\ker e^i=(d\pi)^{-1}(\R D)$ we have
\[
             \omega_i\wedge\omega_j=2S_{ij}\,\sigma\wedge\theta^{123}.
\]
In particular, every nonzero linear combination of the $\omega_i$ has positive
wedge square for the orientation $\sigma\wedge\theta^{123}$. This is where the
inequality in \eqref{conditions} enters the construction.

\subsection{A normal form along a four-plane}
The triple \eqref{triple} also appears in Chihara's study of $\SO(3)$-invariant
$G_2$-cobordisms \cite[Lemmas~9, 11 and~13]{Ch}, where the interval form plays the role
of $\sigma$. We use Donaldson's description of a positive form along a coassociative
four-plane by a definite triple \cite[\S2]{Do}. Changing the complement of $V$
eliminates the terms in \eqref{seven} with two $e$ factors. We recall the linear
argument of \cite[(10)--(11)]{Do} to fix the sign of the remaining coefficient.

\pdfbookmark[3]{Lemma 2.2. Choice of complement}{choice-complement}
\begin{lemma}\label{complement}
Let $V$ be a four-plane in a seven-dimensional vector space $W$. Suppose that a three-form
$\Phi$ vanishes on $V$ and that $E_1,E_2,E_3$ project to a basis of $W/V$.
Assume that in a coframe $(u^0,u^1,u^2,u^3)$ of $V$,
\[
        \Phi(E_i,\cdot,\cdot)|_V
          =\omega_i^0:=u^0\wedge u^i+u^j\wedge u^k
          \qquad ((i,j,k)\ \text{cyclic}).
\]
There are unique lifts $\bar E_i\in E_i+V$ such that
$\Phi(\bar E_i,\bar E_j,V)=0$ for all $i,j$. Then $\Phi$ is positive if and only if $\Phi(\bar
E_1,\bar E_2,\bar E_3)<0$.
\end{lemma}

\begin{proof}
Give $V$ the Euclidean metric in which the $u^a$ are orthonormal. The endomorphisms defined by
$\ang{J_i v,w}=\omega_i^0(v,w)$ satisfy $J_i^2=-\id$ and $J_1J_2=J_3$ cyclically. Replacing
$E_i$ by $E_i+v_i$ changes the covector $\Phi(E_i,E_j,\cdot)|_V$ by
\[
                        (J_i v_j-J_j v_i)^\flat .
\]
The quadratic term vanishes since $\Phi|_V=0$. These three covectors,
one for each $i<j$, define a linear map $V^3\to (V^*)^3$. In the kernel we have
$v_2=-J_3v_1$ and $v_3=J_2v_1$. The equation $J_2v_3=J_3v_2$ then gives
$-v_1=v_1$, so the map is invertible.

Extend the $u^a$ by zero on the new complement. Let $f^i$ annihilate $V$ and be dual to $\bar
E_i$. With $p=-\Phi(\bar E_1,\bar E_2,\bar E_3)$ we have
\begin{equation}\label{normal}
                   \Phi=-p f^{123}+\sum_i f^i\wedge\omega_i^0 .
\end{equation}
For $p=1$ this is the standard compact $G_2$ form. In the coframe
$(f^1,f^2,-f^3,u^0,u^1,u^2,u^3)$ its expression in index notation is
\[
                123+145+167+246-257-347-356.
\]
For $p>0$ the same expression holds after rescaling $f$ by $p^{1/3}$ and $u$ by $p^{-1/6}$.
For the converse, put $\mu=f^{123}\wedge u^{0123}$. Define $b_\Phi$ by
$b_\Phi(v,v)\,\mu=\tfrac16(\iota_v\Phi)^2\wedge\Phi$. In the coframe $(f,u)$
its matrix is
\[
  [b_\Phi]=-\operatorname{diag}(p I_3,I_4).
\]
Indeed, for $p>0$ the standard coframe above has volume $-p^{1/3}\mu$ and
the metric has blocks $p^{2/3} I_3$ and $p^{-1/3} I_4$. The entries of
$[b_\Phi]$ are polynomial in $p$, so the formula holds for all real $p$.
For a positive three-form, $b_\Phi$ is a nonzero multiple of the Euclidean metric
in a standard coframe. Here it is degenerate at $p=0$ and indefinite for $p<0$.
\end{proof}

\pdfbookmark[3]{Proof of Proposition 2.1}{proof-lift}
\begin{proof}[Proof of Proposition~\ref{lift}]
Write $K_{ij}=S_{ij}+\sum_k\epsilon_{ijk}c_k$ with $\epsilon_{123}=1$. Put $T=S^{1/2}$,
$\rho=\det T$ and introduce the coframe
\[
 f=\rho^{-1}Te,\qquad u^0=\rho\sigma,\qquad
 (u^1,u^2,u^3)^t=T(\theta+c\sigma).
\]
Writing $\widehat\theta_i=\theta^j\wedge\theta^k$ cyclically, we have
$\widehat{T\theta}=\rho T^{-t}\widehat\theta$. The translation by $c\sigma$ adds
$c_j\sigma\wedge\theta^k-c_k\sigma\wedge\theta^j$ to $\widehat\theta_i$, accounting
for the skew part of $K$. Since $T^tT=S$, we obtain
\[
       \sum_i e^i\wedge\omega_i=\sum_i f^i\wedge\omega_i^0,\qquad
       \eta=m\det(S)\,f^{123}.
\]
The coframe change has determinant one.

Apply Lemma~\ref{complement} to $\varphi_0$ with $V=\ker e$ and the first three vectors
of the frame dual to $(f,u)$. The same complement works for every $L$, since $\eta$
vanishes whenever one argument lies in $V$. With $a=\varphi_0(\bar E_1,\bar E_2,\bar E_3)$,
the parameter in \eqref{normal} and the positivity threshold are
\[
               p_L=Lm\det S-a,\qquad L_*=\frac{a}{m\det S}.
\]
In the product coframe the coefficients of \eqref{seven} depend only on $x\in B$.
Solving the invertible system in the lemma gives a smooth function $L_*$. The local
thresholds agree on overlaps because they describe the same interval of positivity.
The resulting function on $B$ attains a maximum by compactness.
\end{proof}

\begin{remark}\label{density}
For $L>\max_B L_*$ the volume density in the product coframe is
\[
              dV_{\varphi_L}=p_L^{1/3}|e^{123}\wedge\sigma\wedge\theta^{123}|.
\]
The change of complement has determinant one, and the final rescaling in
Lemma~\ref{complement} has determinant $p_L^{1/3}$. Thus the total volume is strictly
increasing and strictly concave in $L$.

The distribution $V=(d\pi)^{-1}(\R D)$ is tangent to the pullback of the orbit
foliation of $D$. Its leaves are coassociative since $\varphi_L$ restricts to
zero on them.
\end{remark}

\newpage
\section{Visual measures and circle coordinates}\label{visual}

To construct the flow in Theorem~\ref{base}, we first choose a coordinate on each
circle fibre in which the geodesic directions have mean zero.

\subsection{Boundary data}
Equip $\Sigma$ with a hyperbolic metric and set $\Pi=\pi_1(N)$. Let
$\Cinf=\partial_\infty\widetilde\Sigma$ be the oriented ideal circle. The action of $\Pi$
by conjugation on its normal subgroup $\pi_1(\Sigma)$ induces an action on the Gromov
boundary $\Cinf$. It preserves orientation since the monodromy does. On the surface subgroup
this is the usual minimal boundary action of the deck group. The Cannon--Thurston
theorem \cite[Main Theorem, \S4]{CT} gives a continuous $\pi_1(\Sigma)$-equivariant surjection
\[
                  F\colon\Cinf\longrightarrow\partial_\infty\HH^3 .
\]
In fact $F$ is $\Pi$-equivariant. For a nontrivial $h\in\pi_1(\Sigma)$, iterate a
point distinct from the repelling point of $h$ whose image is also distinct from
the repelling point on the sphere. Such a point exists by surjectivity. Passing
to the limit shows that $F$ carries the attracting point of $h$ to the attracting
point of its action on the sphere. Applying this to $ghg^{-1}$ for $g\in\Pi$
gives equivariance on a dense set, hence everywhere.

Write $g$ for the hyperbolic metric on $\HH^3$ and fix $o\in\HH^3$. Let $\mu_x$ be the
visual probability measure at $x$ and $v(x,\xi)$ the unit vector at $x$ pointing to
$\xi\in\partial_\infty\HH^3$. In curvature $-1$ the density $P(x,\xi)=d\mu_x/d\mu_o(\xi)$ satisfies
\begin{equation}\label{vis}
 d_x\log P=2v^\flat,\qquad
 \nabla_z v=-z+\ang{v,z}v,\qquad
 \divg(Pv)=0 .
\end{equation}
For example, in upper half-space with $\xi=\infty$ and height $y$, one has $v=y\partial_y$ and
$P=y^2/y(o)^2$. This gives the first two identities. The last follows since $\divg v=-2$.

\subsection{Lifting the visual measures}
Fenley, Mann and Potrie \cite[\S4.1]{FMP} use Tholozan's change of coordinate
\cite{To} with a fixed visual measure, assuming that almost every point of the
sphere has a unique preimage. We lift $\mu_x$ to the circle over $x$ by averaging
along rays, without any assumption on the multiplicities of $F$.

\pdfbookmark[3]{Lemma 3.1. Equivariant lifts}{lift-measures}
\begin{lemma}\label{measure}
There are atomless probability measures $\nu_x$ of full support on $\Cinf$
such that for~$g\in\Pi$,
\begin{equation}\label{lifts}
 F_*\nu_x=\mu_x,\qquad \nu_{gx}=g_*\nu_x,\qquad
 d\nu_x(p)=P(x,F(p))\,d\nu_o(p).
\end{equation}
\end{lemma}

\begin{proof}
First choose a Borel section $s$ of $F$. Parametrize the circle by a compact interval with its
endpoints identified and select the least parameter in each fibre. The sublevel sets of the
selected parameter are compact images of intervals.

Choose a nonnegative $\chi\in C_c^\infty(\HH^3)$ with $\sum_{g\in\Pi}\chi(g^{-1}y)=1$.
To obtain $\chi$, divide a nonnegative bump function by the sum of its translates,
choosing the bump so that this sum is everywhere positive. For $y\in\HH^3$ set
\[
     \kappa_{y,\xi}=\sum_{g\in\Pi}\chi(g^{-1}y)\,
                           \delta_{g s(g^{-1}\xi)} .
\]
These probability measures are supported on $F^{-1}(\xi)$ and satisfy
$\kappa_{gy,g\xi}=g_*\kappa_{y,\xi}$. For fixed $\xi$ the map $y\mapsto\kappa_{y,\xi}$ is
uniformly Lipschitz in total variation. The atoms are fixed, and the weights have
uniformly bounded gradients and bounded overlap by proper discontinuity and
compactness of $\operatorname{supp}\chi$.

Let $c_{x,\xi}$ be the unit-speed ray from $x$ to $\xi$. Set
\[
 \kappa^T_{x,\xi}=\frac1T\int_0^T\kappa_{c_{x,\xi}(t),\xi}\,dt,
 \qquad \nu_x^T=\int_{\partial_\infty\HH^3}\kappa^T_{x,\xi}\,d\mu_x(\xi).
\]
The kernels are Borel, so both integrals are defined on bounded Borel test functions.
Equivariance gives $\nu_{gx}^T=g_*\nu_x^T$, and support on the fibres of $F$ gives
$F_*\nu_x^T=\mu_x$.

\pagebreak[3]
To recover the density in \eqref{lifts}, compare the rays from $x$ and $o$ to $\xi$.
After a fixed time shift their distance tends to zero. Indeed, putting $\xi$ at
infinity in upper half-space, one need only match the heights of the two rays.
The averaging intervals then differ at the ends by a length independent of $T$.
On the overlap the Lipschitz estimate bounds the integrand by a function tending
to zero. Taking time averages gives
\[
          \|\kappa^T_{x,\xi}-\kappa^T_{o,\xi}\|_{\tv}\longrightarrow0.
\]
On $F^{-1}(\xi)$ the density $P(x,F(\cdot))$ is constant with value $P(x,\xi)$.
Integrating over $\xi$ and applying dominated convergence therefore gives
\[
             \|\nu_x^T-P(x,F(\cdot))\,\nu_o^T\|_{\tv}\longrightarrow0.
\]
By compactness of $\Cinf$, choose a sequence $T\to\infty$ along which $\nu_o^T$
converges weakly to $\nu_o$. Set $\nu_x=P(x,F(\cdot))\,\nu_o$. By continuity of
this density and the preceding estimate, $\nu_x^T$ converges weakly to $\nu_x$
for every $x$ along the same sequence. Thus \eqref{lifts} holds. Since $\mu_x$ has no atoms,
neither does $\nu_x$. Positivity of $P$ gives the measures a common support. This support
is invariant under the surface group, so minimality forces it to be all of $\Cinf$.
\end{proof}

\subsection{Circle coordinates and horizontal lifts}\label{coordinates}
Let $B=(\HH^3\times\Cinf)/\Pi$ for the diagonal action. Over a lifted open subset of $N$, fix
$p_0\in\Cinf$ and set
\begin{equation}\label{r}
       r_p(x)=\nu_x([p_0,p])\pmod{\Z}\in\R/\Z ,
\end{equation}
using the positively oriented arc. By Lemma~\ref{measure} this is an oriented
circle coordinate sending $\nu_x$ to Lebesgue measure. By \eqref{lifts} the maps
$p\mapsto r_p(x)$ vary continuously in the uniform topology, so $(x,r)$ gives a
local trivialization. On overlaps we may use a common lift by equivariance. Changing
the origin gives $r'=r+c(x)$, where $c$ is the signed measure of a fixed arc.
Differentiating \eqref{lifts} under the integral shows that $c$ is smooth.
Thus $B$ is a smooth principal circle bundle. Write
\[
        U=\partial_r,\qquad R_t(x,r)=(x,r+t),\qquad
        \Omega=\vol_g\wedge dr .
\]
The volume form is global since $\vol_g\wedge dc=0$.

When the base point $x$ moves, we can hold either the circle coordinate $r$ or the
boundary label $p$ fixed. The distinction matters because $r_p(x)$ varies with $x$.
To describe differentiation at fixed $p$, put
\[
       P_p(x)=P(x,F(p)),\qquad v_p(x)=v(x,F(p)),\qquad a_p(x)=d_x r_p .
\]
At $(x,r)$ let $p$ be the unique label with $r_p(x)=r$ and write $v=v_p$, $a=a_p$.
The horizontal lift of $z\in T_xN$ at fixed $p$ and the one-form annihilating these
lifts are
\[
                  H_z=z+a(z)U,\qquad \alpha=dr-a .
\]
Both are intrinsic, since $a$ changes by $dc$ when the origin changes. We use the
pullback of the Levi-Civita connection of $g$ to differentiate base tensors. A base
covector acts on a vector in $TB$ through its projection to $TN$.

The field $v$ is continuous. For the regularity of $a$, parametrize $\Cinf$ by
$s=\nu_o([p_0,p])$ and write $p=p(s)$. In local lifts,
\[
 r_{p(s)}(x)=\int_0^s P(x,F(p(u)))\,du,\qquad
 \partial_s r_{p(s)}(x)=P_{p(s)}(x)>0 .
\]
All $x$-derivatives of this integral and their first $s$-derivatives are jointly
continuous. The inverse function theorem thus gives $a\in C^1$ in $(x,r)$.
Differentiating \eqref{r} at fixed $p$ and using \eqref{vis} gives
\begin{equation}\label{horizontal}
 a(x,r)=2\int_0^r v(x,u)^\flat\,du,\qquad
 \partial_r a=2v^\flat,\qquad \nabla_{H_z}v=-z+\ang{v,z}v .
\end{equation}
The integral is periodic because $F_*\nu_x=\mu_x$ and the spherical average of the
unit vectors is zero. The last identity differentiates $v$ only along a leaf of
constant $p$. Finally,
\begin{equation}\label{alpha}
                         d\alpha=2v^\flat\wedge\alpha.
\end{equation}
Both sides vanish on pairs of vectors tangent to a leaf. On $(H_z,U)$ they
both give $\partial_r a(z)=2\ang{v,z}$ by \eqref{horizontal}.

\pagebreak[3]
\section{Smoothing with exact volume contraction}\label{smoothing}

In a circle chart the continuous field $X=H_v$ takes the form
\[
                  X=v+wU,\qquad w=a(v).
\]
Both components have zero mean on each fibre. For $v$ this follows from the visual
measure, and for $w$ from \eqref{horizontal}. Indeed,
\begin{equation}\label{meanzero}
   \int_0^1 v\,dr=0,\qquad w=\tfrac14\partial_r|a|_g^2,\qquad
   \int_0^1 w\,dr=0.
\end{equation}
Equivalently, $\int_0^1 R_t^*X\,dt=0$.

Choose an even, nonnegative $k\in C_c^\infty((-1,1))$ of integral one. For $0<\eps<1/4$
periodize $k_\eps(t)=\eps^{-1}k(t/\eps)$ and put
\begin{equation}\label{smooth}
      X_\eps=\int_{\R/\Z} k_\eps(t)R_t^*X\,dt
                    =v_\eps+w_\eps U .
\end{equation}
Evenness will be used only in Section~\ref{est}.

\pdfbookmark[2]{Proposition 4.1. A smooth field and a primitive}{smooth-field}
\begin{proposition}\label{exact}
The field $X_\eps$ is smooth and, for small $\eps$, nowhere zero. The three-form
$\eta_\eps=\iota_{X_\eps}\Omega$ has the smooth primitive
\begin{equation}\label{explicit}
                \gamma_\eps=\int_0^1 t\,R_t^*(\iota_U\eta_\eps)\,dt .
\end{equation}
\end{proposition}

\begin{proof}
Although \eqref{smooth} averages only in the circle direction, it also gives smooth
dependence on $x$. To see why, integrate over the boundary labels $p$. Along each fibre
$dr_p=P_p\,d\nu_o(p)$, so
\begin{equation}\label{integral}
 (v_\eps,w_\eps)(x,r)=
 \int_{\Cinf} k_\eps(r_p(x)-r)\,\big(v_p,a_p(v_p)\big)P_p\,d\nu_o(p).
\end{equation}
For fixed $p$ the integrand is smooth in $(x,r)$. The $x$-derivatives of $P_p$ and
$v_p$ are locally bounded uniformly in $p$ by compactness of the ideal sphere.
The integral for $r_p$ gives the same bounds for $r_p$ and $a_p$. For each
fixed $\eps>0$ we may therefore differentiate under the integral to all orders.
Since $v_\eps\to v$ uniformly and $|v|=1$, the field is nonzero for small~$\eps$.

\smallskip
\noindent\emph{Closedness.}
To compute the divergence of $X_\eps$ with respect to $\Omega$, differentiate
\eqref{integral} in $x$ at fixed $r$. Since $\divg(P_pv_p)=0$ by \eqref{vis}, only the
derivative of the kernel contributes. Thus
\[
   \divg v_\eps=\int_{\Cinf}k_\eps'(r_p-r)\,a_p(v_p)P_p\,d\nu_o(p)
                  =-\partial_r w_\eps .
\]
It follows that $d\eta_\eps=0$.

\smallskip
\noindent\emph{Exactness.}
Since $R_t$ preserves $\Omega$ and convolution preserves the zero mean in
\eqref{meanzero}, the circle average of $\eta_\eps$ vanishes. For any closed
form $\tau$, Cartan's formula gives
$d R_t^*(\iota_U\tau)=\frac{d}{dt}R_t^*\tau$. Integrating by parts and using
$R_1=\id$, we obtain
\[
  d\gamma_\eps=\int_0^1 t\,\frac{d}{dt}R_t^*\eta_\eps\,dt
        =\eta_\eps-\int_0^1R_t^*\eta_\eps\,dt=\eta_\eps .\qedhere
\]
\end{proof}

\begin{remark}\label{euler}
On this bundle, closedness of $\eta_\eps$ and vanishing of the horizontal average already imply
exactness. The restriction of $B\to N$ to $\Sigma$ is the ideal circle bundle of the surface.
Sending an ideal point to the unit vector pointing towards it gives a fibrewise
homeomorphism with the unit tangent bundle of $\Sigma$. Thus the Euler number
is $\pm\chi(\Sigma)\ne0$. By
the Gysin sequence every class in $H^1(B;\R)$ is pulled back from $N$. For the projection
$p_B\colon B\to N$ and any closed one-form $\lambda$ on $N$ we have
\[
 \int_B p_B^*\lambda\wedge\eta_\eps
       =\int_N\lambda\left(\int_0^1 v_\eps\,dr\right)\vol_g=0.
\]
Poincar\'e duality then gives $[\eta_\eps]=0$.
\end{remark}

\pagebreak[3]
\section{Expansion on the normal bundle}\label{est}

\subsection{Cancellation in the vertical component}
The derivative of $v_\eps$ in the circle direction can grow as $\eps\to0$.
To control its contribution we need a sharper estimate for the component of $X_\eps$
transverse to the leaves of constant boundary label. Write
\[
       \delta_\eps=\alpha(X_\eps)=w_\eps-a(v_\eps),\qquad
       X_\eps=H_{v_\eps}+\delta_\eps U.
\]
We use a single modulus of continuity for both $v_\eps$ and $\delta_\eps$. Set
\[
 \omega_\eps=\sup\big\{|v(x,r+t)-v(x,r)|:\ (x,r)\in B,\ |t|\le 2\eps\big\}.
\]
This quantity is independent of the circle origins and tends to zero by compactness.
All estimates are uniform on a finite cover by relatively compact charts.

\pdfbookmark[3]{Lemma 5.1. Derivative estimates}{derivative-bounds}
\begin{lemma}\label{bounds}
For every unit vector $z\in T_xN$ we have
\begin{align}
 \nabla_{H_z}v_\eps&=-z+\ang{v,z}v+O(\omega_\eps),&
 \nabla_Uv_\eps&=O(\omega_\eps/\eps),\label{upper}\\
 |\delta_\eps|+|H_z\delta_\eps|&=O(\eps\omega_\eps^2),&
 |U\delta_\eps|&=O(\omega_\eps^2).\label{lower}
\end{align}
\end{lemma}

\begin{proof}
Let $p$ label the centre $r=r_p(x)$ and $p'$ the integration variable in
\eqref{integral}. Put
\[
 t_{p'}=r_{p'}-r_p,\qquad d\lambda(p')=k_\eps(t_{p'})P_{p'}\,d\nu_o(p').
\]
Near the support of the kernel choose the lift with $|t_{p'}|<1/2$. In this
coordinate $d\lambda=k_\eps(t)\,dt$, so $\lambda$ has mass one.
Differentiation along $H_z$ fixes $p$ and $p'$, so
\[
 H_z t_{p'}=(a_{p'}-a_p)(z),\qquad |a_{p'}-a_p|\le 2|t_{p'}|
\]
by \eqref{horizontal}. Along $U$ the centre moves while $x$ and $p'$ stay fixed, so
$Ut_{p'}=-1$. Differentiating the measure gives
\begin{align*}
 H_z(d\lambda)&=\big(k_\eps'(t_{p'})(a_{p'}-a_p)(z)
                  +2k_\eps(t_{p'})\ang{v_{p'},z}\big)P_{p'}\,d\nu_o(p'),\\
 U(d\lambda)&=-k_\eps'(t_{p'})P_{p'}\,d\nu_o(p').
\end{align*}
Both derivatives have mass zero. On the short lift,
\[
 \int |t k_\eps'(t)|\,dt=O(1),\qquad
 \int |k_\eps'(t)|\,dt=O(\eps^{-1}).
\]
Thus the total variations of $H_z(d\lambda)$ and $U(d\lambda)$ are $O(1)$ and
$O(\eps^{-1})$, respectively.

\smallskip
\noindent\emph{Horizontal component.}
Subtracting $v_p$ in the term involving $H_z(d\lambda)$ gives
\[
 \nabla_{H_z}v_\eps=
   \int_{\Cinf}(-z+\ang{v_{p'},z}v_{p'})\,d\lambda
    +\int_{\Cinf}(v_{p'}-v_p)\,H_z(d\lambda).
\]
Since $|v_{p'}-v_p|\le\omega_\eps$ on the support, this proves the first estimate
in \eqref{upper}. Integrating the same difference against $U(d\lambda)$ gives the second.

\smallskip
\noindent\emph{Vertical component.}
By definition, $\delta_\eps=\int (a_{p'}-a_p)(v_{p'})\,d\lambda(p')$.
The cancellation comes from the identity
$2\ang{v_s,v_{p'}}=2-|v_s-v_{p'}|^2$ for unit vectors. Substituting this identity
into the integral in \eqref{horizontal} gives
\begin{equation}\label{cancel}
 (a_{p'}-a_p)(v_{p'})=2t_{p'}-I(p,p'),\qquad
 I(p,p')=\int_p^{p'} |v_s-v_{p'}|^2 P_s\,d\nu_o(s),
\end{equation}
where we take the short arc in the $r$ coordinate, with a minus sign if $t_{p'}<0$.
We estimate $I$ only for $|t_{p'}|\le\eps$ and extend products with the kernel by zero.
Since $k_\eps$ is even, the integral of $2t_{p'}$ against $d\lambda$ vanishes at every
centre. Hence
\[
    \delta_\eps=-\int_{\Cinf}I(p,p')\,d\lambda(p'),\qquad
    |I(p,p')|\le |t_{p'}|\omega_\eps^2 .
\]
Along $H_z$ both endpoints have fixed labels. The arc between them is locally
fixed since $|t_{p'}|<1/2$. By \eqref{vis},
\[
 |\nabla_z(v_s-v_{p'})|\le 2|v_s-v_{p'}|,\qquad
 |d_x\log P_s(z)|\le 2,
\]
so $|H_z I|\le 6|t_{p'}|\omega_\eps^2$. To differentiate along $U$, use $r_s$ as the
integration variable in \eqref{cancel}. Only the lower endpoint moves, giving
$UI=-|v_p-v_{p'}|^2$. No derivative of the boundary map occurs. For
$Z=H_z$ or $U$, we now have
\[
 Z\delta_\eps=-\int_{\Cinf} (ZI)\,d\lambda-\int_{\Cinf} I\,Z(d\lambda).
\]
For $H_z$ both terms are $O(\eps\omega_\eps^2)$. For $U$ the derivative of
the kernel contributes a factor $\eps^{-1}$, and both terms are $O(\omega_\eps^2)$.
This proves \eqref{lower}.
\end{proof}

\pagebreak[3]
\subsection{The Lorentz metric}
Lemma~\ref{bounds} suggests measuring a vertical vector $yU$ by $|y|/\eps$.
Indeed, when $|y|\le\eps$, the term $y\nabla_U v_\eps$ is $O(\omega_\eps)$.
On this scale $\delta_\eps/\eps$ and its horizontal derivatives are
$O(\omega_\eps^2)$.

\pdfbookmark[3]{Proof of Theorem B}{proof-B}
\begin{proof}[Proof of Theorem~\ref{base}]
Take $D=-X_\eps$ and $\gamma=-\gamma_\eps$. Proposition~\ref{exact} gives the first
condition in \eqref{conditions}. For the second, we need a quadratic form on $TB$
with kernel $\R X_\eps$. Since $\alpha$ need not annihilate $X_\eps$, we correct
it by a multiple of a base covector. Set
\[
   \ell=\frac{v_\eps^\flat}{|v_\eps|^2},\qquad
   \zeta=\alpha-\delta_\eps\ell,\qquad
   q_\eps=g-\frac{(v_\eps^\flat)^2}{|v_\eps|^2}-\eps^{-2}\zeta^2 ,
\]
where squares of one-forms denote tensor squares. We have $\ell(X_\eps)=1$,
$\zeta(X_\eps)=0$ and $\zeta(U)=1$. The first two terms of $q_\eps$ together
annihilate $X_\eps$, so $q_\eps$ descends to $Q$. Each class in $Q$ has a
unique representative in $\ker\ell$, of the form
\[
             W=H_z+yU,\qquad z\perp v_\eps .
\]
Then $\zeta(W)=y$ and $q_\eps(W,W)=|z|^2-(y/\eps)^2$. Thus $q_\eps$ defines a $C^1$ Lorentz
metric on $Q$, time-oriented by the class of $U$.

To prove positivity on $Q$, it suffices to establish the uniform estimate
\begin{equation}\label{expand}
 \tfrac12(\Lie_D q_\eps)(W,W)=
 |z|^2+2(y/\eps)^2
 +O(\omega_\eps)\big(|z|^2+(y/\eps)^2\big).
\end{equation}
\smallskip
\noindent\emph{Horizontal contribution.}
For the pullback metric we have
\[
 \tfrac12(\Lie_{X_\eps}g)(W,W)=\ang{\nabla_W v_\eps,z}.
\]
Indeed, in normal coordinates at $x$ the pullback metric has only base components,
and their first derivatives vanish over $x$. Since $v_\eps^\flat(W)=0$, the Lie
derivative of the middle term in $q_\eps$ vanishes on $(W,W)$. Now
$|v-v_\eps|\le\omega_\eps$ and $z\perp v_\eps$, so \eqref{upper} gives
\[
 -\ang{\nabla_Wv_\eps,z}=|z|^2+
 O(\omega_\eps)\big(|z|^2+\eps^{-1}|y|\,|z|\big).
\]

\smallskip
\noindent\emph{Vertical contribution.}
Since $\zeta(X_\eps)=0$, Cartan's formula gives
$\Lie_{X_\eps}\zeta=\iota_{X_\eps}d\zeta$. Substituting
$d\zeta=d\alpha-d\delta_\eps\wedge\ell-\delta_\eps\,d\ell$
and using \eqref{alpha}, $\ell(W)=0$ and $\ell(X_\eps)=1$, we obtain
\begin{align*}
 (\Lie_{X_\eps}\zeta)(W)
  &=2\big(\ang{v,v_\eps}y-\delta_\eps\ang{v,z}\big)
       +d\delta_\eps(W)-\delta_\eps\,d\ell(X_\eps,W)\\
  &=2y+O(\omega_\eps^2)(|y|+\eps|z|).
\end{align*}
To justify the second line, observe that $1-\ang{v,v_\eps}$ is the average of
$\tfrac12|v_p-v_{p'}|^2$ with respect to the measure in Lemma~\ref{bounds}.
Since $|v_\eps|$ is uniformly bounded away from zero, \eqref{upper} gives
$\nabla_{H_z}\ell=O(|z|)$ and $\nabla_U\ell=O(\omega_\eps/\eps)$. Writing
$\bar W$ for the projection of a vector $W$ to $TN$, torsion-freeness gives
\[
 d\ell(W_1,W_2)=(\nabla_{W_1}\ell)(\bar W_2)-(\nabla_{W_2}\ell)(\bar W_1).
\]
Substituting $X_\eps=H_{v_\eps}+\delta_\eps U$ and using \eqref{lower} gives
\[
 |d\ell(X_\eps,H_z)|\le C|z|,\qquad
 |d\ell(X_\eps,U)|\le C\omega_\eps/\eps .
\]
In particular, the potentially large vertical derivative is multiplied by
$\delta_\eps=O(\eps\omega_\eps^2)$. Together with \eqref{lower} these bounds
give the stated error estimate.

\medskip
\noindent\emph{Positivity.}
Since $D=-X_\eps$ and $\zeta(W)=y$, the two contributions combine to give
\[
 \tfrac12(\Lie_D q_\eps)(W,W)
    =-\ang{\nabla_Wv_\eps,z}+\eps^{-2}y\,(\Lie_{X_\eps}\zeta)(W).
\]
The mixed terms are bounded by $C\omega_\eps |z|\,|y|/\eps$. The inequality
$2|z|\,|y|/\eps\le |z|^2+(y/\eps)^2$ proves \eqref{expand}.

Since $\omega_\eps\to0$, we can fix $\eps$ so small that \eqref{expand} is strictly
positive on every nonzero class. Approximate $q_\eps$ in $C^1$ by a smooth
section of $\operatorname{Sym}^2 Q^*$.
For fixed $D$, the operator $\Lie_D$ is continuous from $C^1$ to $C^0$ on these
sections. Compactness therefore preserves the strict inequality, the signature and
the timelike character of $U$ under sufficiently close approximation. Pulling the
resulting metric back to $TB$ gives kernel exactly $\R D$.
\end{proof}

\section{Topology of the examples}\label{topology}

\pdfbookmark[2]{Proof of Theorem A}{proof-A}
\begin{proof}[Proof of Theorem~\ref{main}]
Let $N$ be the mapping torus of a smooth representative of an orientation-preserving
pseudo-Anosov mapping class on a closed oriented surface of genus at least two.
Thurston's hyperbolization theorem for surface bundles \cite[Theorem~0.1]{Th}
implies that $N$ is hyperbolic. Apply Theorem~\ref{base} and Proposition~\ref{lift}. Both $N$
and the circle are aspherical, so the homotopy sequence of the circle bundle shows that $B$ is
aspherical. The universal cover of $G/\Lambda$ is the universal covering group of $\PSL(2,\R)$,
diffeomorphic to $\R^3$. The same argument applied to $M\to B$ proves asphericity of $M$.

To obtain the prescribed cohomology ring, we choose the surface monodromy and the
lattice separately. All cohomology groups below have integral coefficients.

\smallskip
\noindent\emph{The four-dimensional base.}
For $\Sigma$ of genus two, take the first of the two pseudo-Anosov mapping
classes in Lanneau and Thiffeault \cite[Appendix~C]{LT}. Its action on
$H_1(\Sigma;\Z)$ and the characteristic polynomial are
\[
 A=\begin{pmatrix}
 1&-3&0&1\\
 1&-2&0&1\\
 0&2&2&-1\\
 0&1&1&0
 \end{pmatrix},
 \qquad \det(tI-A)=t^4-t^3-t^2-t+1.
\]
Since $\det(I-A)=-1$, the map $I-A$ is invertible over $\Z$. The mapping torus
sequence gives $H_1(N;\Z)\cong\Z$ via projection to the
circle. The class of the fibre generates $H_2(N;\Z)$ by Poincar\'e duality.

\pagebreak[3]
By Remark~\ref{euler} the Euler class of $B\to N$ evaluates to $\pm2$ on the fibre.
It is therefore $2e$ for a generator $e$ of $H^2(N)$. To obtain a primitive Euler
class, take the circle bundle $B'\to N$ with Euler class $e$. The quotient
$B'/\{\pm1\}$ has Euler class $2e$, since the map $z\mapsto z^2$ squares
the transition functions. It is therefore isomorphic to $B$. The map $B'\to B$ is a fibrewise double cover. Lift $D$ and pull back
$\Omega$, $\gamma$ and $q$ along this local diffeomorphism. Its differential
identifies the new normal bundle with the pullback of $Q$, so both conditions
in \eqref{conditions} persist.

Cup product with $e$ gives isomorphisms $H^0(N)\to H^2(N)$ and
$H^1(N)\to H^3(N)$, the latter by integral Poincar\'e duality. The Gysin sequence yields
\[
       H^1(B')\cong\Z,\qquad H^2(B')=0,\qquad H^3(B')\cong\Z.
\]
The pairing of $H^1(B')$ and $H^3(B')$ is unimodular, so $B'$ has the
cohomology ring of $S^1\times S^3$.

The lift of $U$ represents a timelike section of the new normal bundle. Its
orthogonal complement is an oriented two-plane bundle with Euler class in
$H^2(B')=0$, hence trivial. Choosing an orthonormal frame of this plane and
normalizing the timelike section trivializes the Lorentz frame bundle.
Splitting off the flow direction also trivializes $TB'$.

\smallskip
\noindent\emph{The three-dimensional fibre.}
Let $\Lambda$ be the orientation-preserving $(2,3,7)$ triangle group. Its action
on $G$ by right translation is free even though $\Lambda$ has torsion. Inversion
identifies $G/\Lambda$ with $\Lambda\backslash G$, the unit tangent bundle of the
hyperbolic triangle orbifold. The Seifert homology formula \cite[Remark~2.2]{De} gives
\[
   |H_1(G/\Lambda;\Z)|=|2\cdot3\cdot7-2\cdot3-2\cdot7-3\cdot7|=1.
\]
Thus $G/\Lambda$ is an integral homology three-sphere. Applying Proposition~\ref{lift} over
$B'$ gives an exact $G_2$-structure on
\[
                         M=B'\times(G/\Lambda).
\]
The K\"unneth formula gives the asserted cohomology ring. The right Maurer--Cartan
form gives a global coframe on the fibre, so $M$ is parallelizable. Since $B'$ covers $B$,
the same homotopy argument as above proves that $M$ is aspherical.

\medskip
\noindent\emph{Large first Betti numbers.}
Keeping $B'$ fixed, replace $\Lambda$ by a surface group of genus $h\ge 2$.
The fibre is then diffeomorphic to the unit tangent bundle of the surface.
Its Euler number is nonzero, so its first Betti number is $2h$.
The product again carries an exact $G_2$-structure by Proposition~\ref{lift} and
has $b_1(M)=1+2h$.
\end{proof}

\section*{AI disclosure}
The author chose the problem and developed the geometric construction and proofs
in collaboration with OpenAI's \mbox{GPT-6.3 Astra}. The model also helped identify
relevant papers, wrote code to check algebraic identities, and assisted with drafting
and revision. The author used OpenAI Codex for further checks of the arguments and
references and for editing. The author takes full responsibility for this paper.

\par\addvspace{10pt}

\end{document}